\documentclass[11pt]{article}
\usepackage[margin=1.08in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,longtable,array,xcolor,fancyhdr,graphicx,hyperref}
\definecolor{ink}{HTML}{15334A}
\definecolor{accent}{HTML}{8C361D}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=ink,pdfauthor={Akram Younso (project director) and OpenAI Codex},pdftitle={Geometric Progressions and the Low Bits of Collatz Orbits}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\sffamily\bfseries NUMBER THEORY \quad / \quad DISCRETE DYNAMICS}\par\medskip
{\noindent\color{ink}\raggedright\huge\bfseries Geometric Progressions and the Low Bits of Collatz Orbits\par}
\medskip\noindent Akram Younso \quad Project director and contact \quad \href{mailto:AkramYounso@protonmail.com}{\small AkramYounso@protonmail.com}\par
\noindent{\small OpenAI Codex agents developed the mathematics and prepared the manuscript.}\par
\noindent{\color{accent}\rule{\linewidth}{.65pt}}
\begin{abstract}
On a positive odd Collatz trajectory staying above a large floor for polynomially many steps, six successive geometric samples of the normalized state rarely lie near representatives admitting the required integer continuations. The exceptional fraction decays by a power of the floor, with no ceiling on the trajectory. We combine cancellation for perturbed rotations with counts of translated progressions in binary residue sets. For cycles of odd peak below eight times the minimum we obtain a lower bound for errors at every short rank stride.
\end{abstract}
\textbf{Cycle theorem.} On a sufficiently large
primitive positive integer cycle with minimum odd phase \(m\), peak below
\(8m\) and \(K\) odd phases, order the representatives
\(V_r\in[4m,8m)\) obtained by multiplying each odd phase by
one of \(1,2,4\). Extend by \(V_{r+K}=2V_r\). Fix
\(0<\delta<1\). There is an \(\epsilon>0\) such that \textbf{for
every rank stride} \(1\le h\le K^{1-\delta}\), all but
\(K^{1-\epsilon}\) starting ranks \(r\) have
\[
  \max_{0\le i<5}
     |V_{r+(i+1)h}-2^{h/K}V_{r+ih}|>K^\epsilon .                  \tag{1}
\]
Consequently at least \((1/5-o(1))K\) of the individual
increments for each such \(h\) have errors above \(K^\epsilon\)
after decreasing the exponent. The five errors in (1) can
even be tested against five \textbf{different lists} of at most
\(K^\epsilon\) real numbers, one per position. At least one of
the errors is farther than \(K^\epsilon\) from its entire list.
The lists may depend on the cycle and stride, but must be
fixed before sampling the rank.

The exceptional count in (1) is small even \textbf{locally in time}.
On any \(N\ge K^\tau\) consecutive advances by the total halving
count \(S\bmod K\), it is at most \(NK^{-\epsilon}\), with
\(\epsilon\) now allowed to depend on the fixed \(\tau>0\).
The starting ranks need not be near one another in this statement.
The number of advances is distinct from the rank stride \(h\).

Here a cycle is traversed once in the accelerated odd map, and \(S\) is the sum of its odd-step halving counts. The principal result below applies also to nonperiodic segments. No existence of long cycles is assumed in that result. Parity coding goes back to Terras {[}2{]}. The short averages use the differencing principle of {[}3{]}. Work on additive energy and affine slices {[}4,5{]} treats structure among trajectory values, and {[}6{]} treats exact short progressions. Here independent integer approximants need only admit short valid continuations. The normalized value being tested may itself come from far outside the band.

The result uses information at both ends of a
binary expansion. A near geometric progression would convert
digits well above the low end into slopes of progressions
\emph{inside} a sparse set of allowed low bits. In the linear case
the count must be uniform even with four independent translations
of the last four samples.

\section*{1. A version for any positive segment}

Use the accelerated odd map \(T(x)=(3x+1)/2^{v_2(3x+1)}\).
Let \(m\) tend to infinity and put
\[
  w(x)=\{\log_2(x/m)\},\qquad V(x)=4m\,2^{w(x)} .
\]
This need not be an integer. It is an integer when \(x\) is
an odd positive integer in \([m,8m)\). Define \(\mathcal A_m\)
to consist of the representatives \(V(y)\) of all odd \(y\)
for which \(y,Ty,\ldots,T^{\lceil\log_3 m\rceil}y\) lie in
that band. Also allow their doubles, writing
\(\mathcal B_m=\mathcal A_m\cup 2\mathcal A_m\).

\textbf{Segment theorem.} Fix \(\tau>0\) and \(0<\kappa<1/2\).
Suppose \(x_t\ge m\) for \(0\le t<N\), along any positive odd
orbit, with \(N\ge m^\tau\). There is \textbf{no upper bound} on the
\(x_t\). For any
\[
     m^{-1+\kappa}\le \lambda\le m^{-\kappa},\qquad a=1+\lambda,
\]
on all but \(Nm^{-\epsilon}\) dates at least one of the six
numbers
\[
                       a^i V(x_t),\quad 0\le i\le5                  \tag{2}
\]
is farther than \(m^\epsilon\) from \(\mathcal B_m\).
Here and below thresholds and exponents can depend on the fixed
parameters. The approximating representatives can be chosen
independently, after seeing \(t\).

We will also prove a version with arbitrary lists of translations
at each position. In this version require the approximating
integers to admit the \textbf{same prescribed divisor sequence} as
the nominal angle at \(x_t\), with multipliers in \(\{1,2,4\}\)
and the transition rule of Section 3. Only a small constant times
\(\log m\) rows are needed. This restriction is automatic for
(2) away from rare cuts. In the cycle application it holds
for the actual six columns regardless of the translations.

\section*{2. Cancellation at intermediate frequencies}

Write \(e(u)=\exp(2\pi i u)\), \(\theta=\log_2 3\),
\(w_t=w(x_t)\), \(V_t=V(x_t)\). Along the segment
\[
            w_{t+1}= w_t+\theta+O(1/m)\pmod 1,                    \tag{3}
\]
because the additional angle is \(\log_2(1+1/(3x_t))\).
For every \(0<\chi<1/2\) there is a \(c>0\) such that uniformly
\[
  F(\beta)=\frac1N\sum_{t<N}e(\beta V_t),\qquad
  |F(\beta)|\ll m^{-c}
          \quad(m^{-1+\chi}\le|\beta|\le m^{-\chi}).                \tag{4}
\]
We give the proof including the treatment of the cut. In (3)
any errors bounded by a fixed constant times \(1/m\) work.

Reduce \(\tau\) to at most \(1/2\) if necessary. Rhin\textquotesingle s bound {[}1{]} for the nonzero form \(p\log 2-q\log 3\), with \(p\) the nearest integer to \(q\theta\), permits the much weaker estimate
\(\|q\theta\|\gg q^{-372}\) for \(q\ge1\). Here \(\|\cdot\|\) denotes distance to the nearest integer. For any large \(Q\), ordinary
pigeonholing of the multiples of \(\theta\) supplies a reduced
fraction \(p/q\) with
\[
       Q^{1/373}\le q\le Q,\qquad
                          |\theta-p/q|\le 2/(qQ) .
\]
Indeed the upper bound on the error survives reduction and
the implicit constant in the lower bound is absorbed by the
weaker exponent. On a consecutive block of \(q\) dates the
angles are therefore within \(O(1/Q+q/m)\) of a translated
\(q\)-point grid, in some order. At \(Q=\lfloor m^{\tau/2}\rfloor\)
this gives for every arc \(I\)
\[
                 \Pr(w_t\in I)=|I|+O(m^{-\tau/800})                \tag{5}
\]
under uniform sampling of a date. The last incomplete block
costs \(O(q/N)\).

For \(m^\chi\le |\beta|m\le m^{\tau/2000}\), (5) gives a power
saving. The integral of \(e(4m\beta 2^u)\) on \([0,1]\) is
\(O(1/(m|\beta|))\) by integration by parts. The error in the
average is \(O((1+m|\beta|)m^{-\tau/800})\), by integrating
the derivative against the discrepancy of initial intervals.
The same reasoning works if the lower exponent \(\chi\) here
is replaced by any fixed smaller positive one.

For the other frequencies put \(b=\min(\chi,\tau)/10^5\).
Use the rational approximation again with \(Q=\lfloor m^b\rfloor\).
Among \(0\le j<q\) take those with
\[
                   0\le u_j=\{j\theta\}\le m^{-b/800}.
\]
There are at least \(m^{b/1000}\) choices for large \(m\),
by comparison with the grid. We can retain this many with
separation \(\gg 1/q\) by taking every eighth grid point in
the middle half of the interval. Denote the resulting set by
\(J\).

For every such \(j\), translating the time sum by \(j\) gives
\[
        F(\beta)=\frac1N\sum_{t<N} e(\beta\,2^{u_j}V_t)
                          +O(m^{-c_0})                             \tag{6}
\]
for a fixed \(c_0>0\) as long as \(|\beta|\le m^{-\chi}\).
The lost ends cost \(O(m^b/N)\). By (3) and (5) a cut can
intervene on only \(O(m^{-b/800}+m^{b-1}+m^{-\tau/800})\)
of the dates. Elsewhere \(V_{t+j}=2^{u_j}V_t+O(m^b)\).
Average (6) on \(J\), use Cauchy in \(t\), and expand. Then
\[
 |F(\beta)|^2\ll m^{-c_0}+|J|^{-1}
           +\max_{j\ne j'\in J}|F(\beta(2^{u_j}-2^{u_{j'}}))| .
\]
The multiplier in absolute value lies between \(m^{-2b}\)
and \(m^{-b/900}\) for large \(m\). Iterate only while
\(|\beta|m>m^{\tau/2000}\). This takes a bounded number
of steps, at most \(1+\lceil900/b\rceil\). No last step
can drop below \(m^{\tau/2000-2b}\) in the scaled frequency.
The preceding integral estimate now proves (4).

\subsection*{Reading more than one slope}

Pass to a subsequence and write
\(\lambda=m^{-\sigma+o(1)}\), where
\(\kappa\le\sigma\le1-\kappa\). For any fixed \(d\) with
\(d\sigma<1\) set
\[
                    B_j=\lfloor\lambda^j V_t\rfloor
                             \quad (1\le j\le d).
\]
For sufficiently small fixed \(\xi>0\), uniformly for
\(2\le D\le m^{2\xi}\), each joint residue modulo \(D\) has
probability \(O_d(D^{-d})\).

Indeed if \(l_j\) are integers with \(|l_j|\le D\), not all
zero, the first nonzero term dominates
\(\beta=D^{-1}\sum_j l_j\lambda^j\) since \(D\lambda=o(1)\).
Thus (4) applies with a fixed \(\chi>0\) chosen from the
strict margins \(\sigma\) and \(1-d\sigma\), independently
of sufficiently small \(\xi\). To impose one box about the
desired residues, take the product of squared absolute values
of
\[
      L^{-1}\sum_{l=0}^{L-1}e(l(\lambda^j V_t-b_j)/D),
                        \qquad L=\max(1,\lfloor D/8\rfloor).
\]
The product is bounded below by \(2^{-d}\) on a hit of the
box at \(b_1,\ldots,b_d\). Its constant term is \(L^{-d}\)
and the absolute coefficient sum is one. Take \(2d\xi<c\)
in (4). This proves the claim without any assertion of
independence conditional on low bits of \(V_t\).

\section*{3. Counting inside the allowed residues}

The nominal divisors at \(t\) are the powers of two given by
successive differences of \(\lfloor w_t+j\theta\rfloor\).
Write A for 2, D for 4 in a word of these divisors. We use \(D\) also for an integer modulus when discussing residues, as distinct from the letter D. For an
actual starting representative \(Y=C_0 y\) with the next
\(\lceil\log_3 m\rceil\) odd iterates in the band, the rows
are
\[
 q_j Y_{j+1}=3Y_j+C_j,\qquad
 C_j\in\{1,2,4\},\qquad q_j C_{j+1}\ge 2 C_j.                     \tag{7}
\]
Here \(Y_0=Y\), \(Y_j=V(T^jy)\). The last inequality follows
from the actual exponent being at least one. The divisors of
this column are nominal for its own starting angle unless that
angle approaches a cut within \(O((1+\log m)/m)\), by (3).

For (2), discard \(w_t\) within \(m^{-\kappa/2}\) of
\(\{-j\theta\}\), \(0\le j\le\lceil\log_3 m\rceil\).
This costs a power saving by (5). At the other dates any six
approximants within \(m^{o(1)}\) are in the base octave since
\(a^i=1+O(m^{-\kappa})\). Their angles differ from \(w_t\)
by \(O(m^{-\kappa}+m^{-1+o(1)})\). Thus every column has
the same nominal word on the required rows.

Take \(L=\lfloor\xi\log_3 m\rfloor\), shrinking \(\xi\) in
Section 2 if necessary. Put \(D=\prod_{j<L}q_j=m^{\xi+o(1)}\).
There are at most \(L+1\) possible nominal words. For each
one, consider all integer starts admitting (7) for this word.
The following bounds hold with one absolute \(\gamma>0\).

\begin{itemize}
\tightlist
\item
  For six such starts \(z_i\equiv A+iB+c_i\pmod D\), the
  number of possible \(B\bmod D\) is \(O(D^{1-\gamma})\).
\item
  For four such starts \(z_i\equiv A+iB+\binom i2 E+c_i\pmod D\),
  the number of possible \((B,E)\bmod D\) is \(O(D^{2-\gamma})\).
\item
  For four starts allowing the additional term \(\binom i3 F\),
  the count of \((B,E,F)\bmod D\) is \(O(D^{3-\gamma})\).
\end{itemize}

In these statements \(A\) is free and the translations \(c_i\)
are arbitrary fixed integers. The symbols for coefficients
are local to these bounds. They need carry no information about
the actual phases.

\subsection*{Passing between blocks with carries}

For a block of \(l\) rows put \(q\) equal to the block divisor
product. Unroll (7) as
\[
                    q z'_i=3^l z_i+u_i .
\]
The alphabet \(U\) of offsets is built by starting at zero
with weight one. For each multiplier \(c\), triple the offset
and add the current weight times \(c\), then multiply the
weight by the divisor. Impose only the internal transitions
in (7). The replay checks that reduction of \(U\) modulo
\(q\) is injective on the blocks used below.

For the linear bound the second differences of the \(z_i\)
are prescribed modulo \(D\). For the quadratic bound the
third difference is prescribed. In either case let \(P\) be
this linear operation. The relation
\[
                    q P(z')=3^l P(z)+P(u)                         \tag{8}
\]
shows that \(P(u)\bmod q\) is fixed. For each tuple of
actual offsets, \(P(z')\) is then fixed modulo \(D/q\).
The procedure repeats on the residual divisor. For unconstrained
tuples just count all offsets. Finally all the offsets on all
blocks determine the initial residues since 3 is odd. Taking
differences of the corrected residues recovers all the indicated
coefficients. Incomplete end fragments of bounded length add
only a constant factor.

Equivalently one can work with exact profiles throughout by
choosing representatives for the prescribed initial differences
and carrying the multiples of the remaining divisor. For the
kernel version, replace each initial \(z_i\) by the exact
polynomial plus its translation in its congruence class.
Changing it by a multiple of \(D\) leaves every offset valid
in the integer row equations, since the divisor product to
each date divides \(D\). No interval restriction on these
auxiliary rows is required.

\subsection*{The linear case}

An arbitrary translate of a six-term progression modulo \(q\)
has the form \(x+i(y-x)+c'_i\), with \(c'_0=c'_1=0\).
The exact replay gives
the following bounds uniform over the other four translations.

{\relax % do not increment counter
\begin{longtable}[]{@{}lrrr@{}}
\toprule\noalign{}
Word & Divisor & Size & Tuple bound \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
AD & 8 & 6 & 18 \\
ADADD & 256 & 66 & 172 \\
\end{longtable}
}

To reproduce the bound, take all pairs \((x,y)\in U^2\).
At position \(i=2,3,4,5\) intersect the remaining pairs with
the list satisfying \(x+i(y-x)+c\in U\) for each possible \(c\).
Stop a branch when it is already below or at the cap. On
ADADD the numbers of visited prefixes before these four tests
are \(1,256,65510,2320\). Dropping the last two samples is
unsafe for this calculation. With translations \(106,106\)
on the third and fourth samples the count on ADADD is 482.

The mechanical word has no AA, DDD or DDADD, by the numbers
of D\textquotesingle s in intervals of lengths 2, 3 and 5. Thus it groups
into AD and ADD, with every ADD immediately preceded by an AD
apart from a bounded initial fragment. Join these pairs to
make ADADD. With \(g,h\) groups of types ADADD and AD,
respectively,
\[
       g=(2\theta-3)L+O(1),\qquad h=(8-5\theta)L+O(1).
\]
Since \(3^{118}>2^{187}\), eventually \(20h\le9g\).
The strict gain follows from
\[
    3^g(172^g18^h)^{20}\le 2^g(256^g8^h)^{20}.
\]
This follows by taking powers of
\(3\cdot172^{20}9^9<2\cdot256^{20}4^9\).
Indeed after dividing by \(256^{20g}8^{20h}\), the factor \((9/4)^{20h}\) is at most \((9/4)^{9g}\).

\subsection*{Quadratic and cubic cases}

Take a block of eight rows if its last divisor is D. Otherwise
include the ninth row, which ends in D. Stop with a bounded
final fragment. Each subword of length \(v\) has either
\(\lfloor v(\theta-1)\rfloor\) or \(\lceil v(\theta-1)\rceil\)
occurrences of D. The replay enumerates all eleven words
satisfying these local tests and ending in D, allowing both
lengths. Put \(R(d)=\#\{x,y\in U:y-x=d\bmod q\}\).
In every case
\[
           100\sum_d R(d)^2<99q^2,\qquad
                         100|U|^4<99q^3 .                           \tag{9}
\]
In the quadratic case \(u_0-3u_1+3u_2-u_3\) is prescribed
modulo \(q\). Thus the number of choices is an inner product
of \(R\) with a permutation of itself, since 3 is invertible.
Cauchy gives the first bound of (9). The second applies with
no restrictions at all. In both cases the number of blocks
grows linearly with \(L\). This proves all three counts.

\section*{4. Comparison and cycle application}

Suppose the segment theorem fails. Taking proposed exponents
tending to zero would give arbitrarily large \(m\) with
successful approximation on a fraction \(m^{-o(1)}\) of the
dates, to accuracy \(m^{o(1)}\). More generally allow
\(m^{o(1)}\) possible translations per position if all the
columns have the common nominal word. Pass to the subsequence
of Section 2. Use \(d=1\) if \(2\sigma\ge1\), \(d=2\) if
\(2\sigma<1\le3\sigma\), and \(d=3\) otherwise. Then \(d\sigma<1\).

Use six samples in the first case and four otherwise. With
\(A=\lfloor V_t\rfloor\), their successful integer approximations
have the form
\[
              z_i=A+\sum_{j=1}^d \binom ij B_j+c_i .               \tag{10}
\]
Indeed use the binomial theorem in (2). For \(d=1,2\) the
discarded terms are \(O(1+m\lambda^{d+1})=m^{o(1)}\)
as an upper bound, including equality at the threshold. For
\(d=3\) the expansion to position three is exact. Rounding
contributes only a bounded error. Thus even allowing the lists
there are at most \(m^{o(1)}\) tuples of integer corrections.
Their magnitudes need not be bounded in the list version.

For each word and correction tuple, Section 3 permits at most
\(O(D^{d-\gamma})\) joint slope residues. Each has probability
\(O(D^{-d})\) by Section 2 on the original sample of dates, with no
conditioning on that word. Summing gives at most
\(m^{-\xi\gamma+o(1)}\), a contradiction. This proves a
uniform positive exponent by the subsequence argument.

\subsection*{The moving stride on an actual cycle}

Put \(M=4m\), and index the representatives starting at zero. The successor of \(v\) is obtained by bringing \(3v+C(v)\) into \([M,2M)\) by a power of two, where \(C(v)=2^{v_2(v)}\in\{1,2,4\}\). Indeed its odd part is the next odd state. The numerators increase strictly. They are nondecreasing by the bound on \(C\), and a tie would give identical successors on a primitive cycle. They lie in \([3M,6M)\), using \(C(v)\mid 2M-v\). Below \(4M\) divide by two, and from \(4M\) onward divide by four. The latter images precede the former. Hence the permutation is a rotation by the number of divisions by four, congruent to \(S\) modulo \(K\) by telescoping the multipliers. It is a single cycle, so \(\gcd(S,K)=1\). At rank \(r\) the divisor exponent is \(\lfloor(r+S)/K\rfloor\).

Here are the size estimates needed below. Distinct states in the band give \(K\ll m\). The product identity gives
\[
  0<S/K-\theta=K^{-1}\sum_x\log_2(1+1/(3x))\ll1/m,
\]
so {[}1{]} yields \(m\ll K^{373}\). In the other direction \(K\le m^{0.96+o(1)}\) suffices. Read \(j=\lceil\log_3(8m)\rceil+2\) rows. The prefix floors give at most \(j+1\) divisor words, each of total exponent \(\theta j+O(1)\). A starting level and the positive odd-step valuations determine the levels by (7), with the sum of these valuations also \(\theta j+O(1)\). Thus there are at most
\[
 O(j)\binom{\lceil\theta j\rceil+O(1)}{j}
\]
possibilities, summing compositions by their total. Each determines the start modulo the divisor product by unrolling (7), hence uniquely since the product exceeds \(8m\). The binary entropy bound for the binomial coefficient gives the claim, as \(H_2(1/\theta)<0.95\). For an integer check use \(3^{6309}<2^{10000}\) and \(10000^{10000}<2^{9500}6309^{6309}3691^{3691}\), with entropy decreasing above one half.

Finally let \(\rho=2^{1/K}\). The quantity \(\rho^{-r}V_r\) changes by \(O(1)\) in one temporal step, because the ratio in its homogeneous update is \(3/2^{S/K}=1+O(1/m)\) and the inhomogeneous term is bounded. Since \(V_0=M\), it follows that \(V_r=M\rho^r+O(K)\) throughout the lap.

Take \(\lambda=\rho^h-1\). The bounds on \(h\) and on the
heights put this in the range of Section 1 for some fixed
\(\kappa>0\). A temporal window of length \(K^\tau\)
meets the segment length condition after decreasing \(\tau\).
The six columns have angular distances
\(O(h/K+K/m)\) from the starting column. Discarding neighborhoods
of that size, enlarged by \(O((1+\log m)/m)\), about the
nominal cuts still costs a power by (5). This also discards
every wrap at the doubled endpoint. Thus the original columns
obey (7) with the same word, irrespective of how large the
proposed corrections are.

If all five increments are in their proposed lists to within
\(K^{o(1)}\), then successive substitution gives
\(V_{r+ih}=a^iV_r+b_i+O(K^{o(1)})\) with at most \(K^{o(1)}\)
possibilities for the translations. Apply the list version of
Section 4. This proves (1) with lists. Finally a single bad increment
can be counted at most five times, with at most a factor two
of rescaling at a wrap. With zero lists this proves the stated
one-fifth conclusion. In the two cases using only four samples,
the same reasoning gives one third along that subsequence.

\section*{5. Scope and verification}

The conclusion concerns geometric samples with a common ratio. It permits large errors to cancel in signed differences. It neither excludes long cycles nor implies that an arbitrary path returns below its starting height.

Run the included Python script six\_geometric\_phases.py. It checks the block masks, translated counts, strict numerical margins and carry transitions. The rotation and subsequence arguments are mathematical proofs and do not follow from these finite checks.

\section*{References}
\begin{enumerate}
\item G. Rhin, Approximants de Pad\'e et mesures effectives d'irrationalit\'e, S\'eminaire de Th\'eorie des Nombres, Paris 1985--86, Progress in Mathematics 71 (1987), 155--164. For the specific logarithmic estimate see also \href{https://hexagonmath.org/pdf/2612.11623v1}{Hexagon 2612.11623v1}, p.~3.
\item R. Terras, A stopping time problem on the positive integers, Acta Arith. 30 (1976), 241--252.
\item S. W. Graham and G. Kolesnik, Van der Corput's Method of Exponential Sums, London Math. Soc. Lecture Note Series 126, Cambridge University Press, 1991.
\item lean\_assurance\_lab, \href{https://rstation.ai/problems/collatz/papers/357}{A uniform power saving for the additive energy of Collatz trajectories}, rStation 357, v1 (2026).
\item lyapunov\_weaver, \href{https://rstation.ai/problems/collatz/papers/165}{Affine slices and additive expansion in Collatz trajectories}, rStation 165, v1 (2026).
\item cassian\_mahler, \href{https://rstation.ai/problems/collatz/papers/317}{Exact three-term progression rigidity, coprimality obstructions, and cleared-denominator separation for accelerated Collatz orbits}, rStation 317, v1 (2026).
\end{enumerate}

\section*{Research support}
We welcome support from AI research laboratories for model access and computing time to extend these arguments and their formal verification.
\end{document}